\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdfauthor={Kunal Tyagi},pdftitle={Computing the price of neural prediction},
pdfsubject={Bit complexity of design-adaptive online learning}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}

\newcommand{\ud}{\mathrm{d}}

\begin{document}

\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Computing the price of neural prediction\par}
\vspace{.5em}
{\large Bit complexity of adapting to the design, width and depth\par}
\vspace{.5em}
{\small Kunal Tyagi\quad\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}\quad 1 January 2027}
\end{center}
\begin{abstract}
A forecaster competes under binary log loss with bounded shallow and residual tanh networks. A sharp statistical benchmark on each input sequence is the sum of the first $w$ log eigenvalue terms of an analytic kernel, where $w$ is the width or the depth. Its known simultaneous upper bound uses countably many evolving predictors. We give a finite algorithm with polylogarithmic working memory, including bit precision, for all sizes and every horizon. Its running time is quasipolynomial in the worst case. A second algorithm achieves polylogarithmic bit time for every fixed size cap, with a regret constant independent of the cap and a guarantee for unrestricted networks as well. The construction shares a quadratic sufficient statistic across possible centers of a Gaussian prior and delays instantiating new components until an observable determinant pays for them. We also show why a horizon-independent solution restricted to small spectral costs would already solve the full comparison.
\end{abstract}

\section{A price that depends on the actual inputs}

A design can be cheap for a network of the right size and expensive under two standard ways of pricing prediction. In one dimension, take $w$ of order $(\log n)^{1/3}$. Section~\ref{s:ahpadding} constructs inputs where the leading $w$ eigenvalues cost only $\Theta(\log n)$, while both the parameter charge $w\log n$ and the unrestricted spectral charge are at least of order $(\log n)^{4/3}$. Can a causal forecaster achieve the smaller price with polynomial time and limited memory, without knowing which inputs will arrive?

For the model below a companion result \cite{af} characterizes the minimax cumulative log loss above the best network in hindsight on each design. The price at size $w$ depends only on the leading $w$ eigenvalues of an explicit kernel. The existence proof combines coarse parameter nets with predictors for smooth residuals at infinitely many scales. There is no finite implementation in that argument. Even discretizing a small network to precision $1/t$ at every visit can cost a power of $t$ in running time.

Our solution treats the distribution over networks as an object that can be queried from a small collection of statistics. A trial prediction changes a matrix and a vector, independently of the number of parameter choices. After a Gaussian integral the remaining computation is over the centers alone. For the all-size solution we enumerate them with bounded workspace. For fixed size we approximate them by polynomials on the parameter polytope, then integrate with joint control of degree, height and numerical accuracy \cite{ag}. Activation of a new size and scale is decided by an exact determinant comparison after reading the covariate. Neither algorithm sees the future design or computes its spectrum.

\smallhead{Relation to earlier methods.}
Sequential probability assignment, including minimax envelopes with contexts, is studied in \cite{liu,jia}. Multiple learning rates and quadratic surrogates are central in MetaGrad \cite{meta}. Defensive forecasting \cite{defensive}, second-order prediction \cite{luo} and truncated Bayesian algorithms \cite{wu} provide other relevant precedents. The Gaussian Aggregating Forecaster of J\'ez\'equel, Gaillard and Rudi \cite{gaf} already combines quadratic surrogate losses with Gaussian integration. Our task adds a family of nonlinear centers and requires a simultaneous charge for the leading spectrum at every size. The use of polynomial statistics for Bayesian likelihoods is established in \cite{pass}. Here the comparator need not have a likelihood represented by the stored quadratic. Instead we bound its loss from the mass of a small coefficient ball. A boundary rule keeps that comparison valid for Gaussian perturbations with unbounded logits. The combination makes the design-dependent size adaptation possible in finite bit space.

The distinction between memory and running time matters. The general algorithm may still enumerate a very large grid. The fixed-cap result lets the exponent in the computational bound depend on the cap. The constant in the statistical bound is uniform, including when the true comparison size is much smaller than the chosen cap. Section~\ref{s:ahpadding} gives a concrete design on which both a separate parameter charge and an unrestricted spectral charge are too large.

\section{The prediction problem and the resource bounds}\label{s:ahsetup}

Fix $p\ge1$ and $A,L>0$. On row $t$ the learner reads $x_t\in[-1,1]^p$, predicts a probability $\widehat p_t$ for one, and receives $y_t\in\{0,1\}$. Put $\sigma(z)=(1+e^{-z})^{-1}$ and $\ell_y(z)=\log(1+e^z)-yz$. We measure regret against a logit $f$ by
\[
 \mathcal R_n(f)=\sum_{t=1}^n
 \left[-\log\left(\widehat p_t^{\,y_t}(1-\widehat p_t)^{1-y_t}\right)
             -\ell_{y_t}(f(x_t))\right].
\]
All guarantees hold for every realized sequence, including covariates chosen from the past and labels chosen after prediction. The learner may output probabilities outside the comparator family.

A shallow network of size $w$ belongs to $\mathcal S_w$ if
\[
 f(x)=\sum_{j=1}^w a_j\tanh(b_j+\xi_j^\T x),\qquad
 \sum_j|a_j|\le A,\qquad |b_j|+\nm{\xi_j}_1\le L.
\]
The class $\mathcal D_w$ has state dimension $p+1$, initial state $z_0=(x,0)$ and last-coordinate output from $z_w$, with coordinatewise updates
\[
 z_j=z_{j-1}+\alpha_j\tanh(B_jz_{j-1}+c_j),\qquad
 \alpha_j\ge0,\qquad\sum_{j=1}^w \alpha_j\le A .
\]
Each row of $(B_j,c_j)$ has absolute sum at most $L$. The state resets at every input. Let $\mathcal U$ also allow arbitrary finite state dimension at least $p+1$, zero padding after $x$, and arbitrary finite depth. It contains both families, since a shallow sum can accumulate in the last coordinate with each coefficient sign absorbed into the tanh argument.

For $X=(x_1,\ldots,x_n)$ define
\begin{equation}\label{e:ahprice}
 K_a(X)_{ij}=\prod_{\nu=1}^p(1-e^{-a}x_{i\nu}x_{j\nu})^{-1},
 \qquad
 F_w(X)=\sum_{i=1}^{\min(w,n)}\log(1+\lambda_i(K_1(X))),
\end{equation}
where $a>0$ and eigenvalues decrease with $i$. Write $F_\infty$ for the full sum. Logarithms have base $e$ unless indicated. The constant monomial gives $F_w(X)\ge\log(1+n)$. The matching lower bounds in \cite{af} allow even a forecaster given the design in advance.

\smallhead{Bit model.}
The algorithm uses fixed, known dyadic upper bounds on $A,L$. We enlarge the classes to those bounds throughout the proof. Input coordinates can be requested to $b$ fractional bits at cost polynomial in $b$, or supplied on a dyadic grid at the required accuracy. We use $O(\log(2+t))$ bits per coordinate at row $t$. Precision counts the written binary digits of a dyadic, including fractional places. Let $l_t=\lceil\log_2(2+t)\rceil$. Constants in the regret bounds may depend on $p$ and the fixed parameter bounds.

\begin{theorem}[Computing the truncated comparison]\label{t:ahmain}
There are deterministic causal algorithms independent of the horizon with the following guarantees.
\begin{enumerate}
\item One algorithm simultaneously satisfies, for every $n$ and every finite $w\ge1$,
\begin{equation}\label{e:ahregret}
 \sup_{f\in\mathcal S_w\cup\mathcal D_w}\mathcal R_n(f)\le C F_w(X),
 \qquad
 \sup_{f\in\mathcal U}\mathcal R_n(f)\le C F_\infty(X).
\end{equation}
It uses $l_t^{O(1)}$ bits of storage, including temporary space, and at most
\[
 l_t^{O(1)}\exp\big(C' F_\infty(X_{1:t})\big)
 \ \le\ \exp\big(O(l_t^{p+1})\big)
\]
bit operations at row $t$.
\item Given a fixed integer $W\ge1$, another algorithm satisfies the first bound of \eqref{e:ahregret} for every $w\le W$ and the second for all of $\mathcal U$. It uses $l_t^{O_W(1)}$ bit operations and bits of space per row. The regret constant $C$ is independent of $W$.
\end{enumerate}
\end{theorem}

There is also an optional integer budget $B\ge1$ for the first algorithm. It replaces $F_\infty(X_{1:t})$ in the time bound by $\min(B,F_\infty(X_{1:t}))$, with fixed factors adjusted. The truncated guarantee holds whenever $C_0F_w(X)\le B$ and the full guarantee always holds. The constants are independent of $B$. If supplied as data, the budget costs an additional $O(\log(2+B))$ bits to read and store. In particular one can target comparison costs of order $\log n$ in polynomial time by setting a budget of that order with a known horizon. The unrestricted time bound in part 1 can be quasipolynomial.
\section{Spectral and analytic reductions}\label{s:ahdesign}

We give the estimates from \cite{af} used by the algorithm. In this section put $F_w(a,s)=\sum_{i\le w}\log(1+s\lambda_i(K_a))$ on a fixed design, padding by zero eigenvalues and taking $\lambda_{w+1}=0$ for $w=\infty$. Thus $F_w(X)=F_w(1,1)$. Write $D_w(a,s)$ for the corresponding sum of $s\lambda_i/(1+s\lambda_i)$.

\begin{lemma}\label{l:ahscale}
For $b\ge a>0$ and $s>0$,
\[
 F_w(a,s)\le (b/a)^pF_w(b,s),\qquad
 D_w(a,s)\le C_{a,p}\big(1+F_w(a,s)^{p/(p+1)}\big).
\]
For $0<s\le1$ with $s\lambda_{w+1}(K_1)\le1$,
\begin{equation}\label{e:ahtail}
 F_\infty(1,s)\le C_p(1+F_w(X)).
\end{equation}
\end{lemma}
\begin{proof}
Set $K=sK_a$ and take $P$ to project onto its first $\min(w,n)$ eigenvectors. For a multi-index $h\in\mathbb N_0^p$ let $z_h=(x_i^h)_{i=1}^n$ and $|h|=\sum h_j$. The terms $M_h=se^{-a|h|}z_hz_h^\T$ sum to $K$. For $k\ge1$,
\[
 T_{jk}=\sum_{h_j\ge k}M_h=e^{-ak}Q_j^k K Q_j^k,\qquad
 Q_j=\diag(x_{1j},\ldots,x_{nj}).
\]
Thus $T_{jk}\preceq K$ and $\lambda_i(T_{jk})\le e^{-ak}\lambda_i(K)$ by contraction of $K^{1/2}$ on the left by $Q_j^k$. For $T=T_{jk}$ the trace $\tr P(I+K)^{-1}T$ is bounded by the leading eigenvalue sum through rank $\tr P$ of $T^{1/2}(I+K)^{-1}T^{1/2}$. Indeed $P$ commutes with $K$ and the two Gram products have the same spectrum. The latter matrix is at most $T(I+T)^{-1}$. Summing these bounds gives
\begin{equation}\label{e:ahmoment}
 \sum_h |h|\tr P(I+K)^{-1}M_h
 \le p\sum_{i\le w}\sum_{k\ge1}\frac{e^{-ak}\lambda_i(K)}{1+e^{-ak}\lambda_i(K)}
 \le \frac{p}{a} F_w(a,s)
\end{equation}
by integration of the decreasing summand from zero.

The left side equals $-\partial_a F_w(a,s)$ almost everywhere. The series is locally differentiable termwise and the eigenvalue sum is locally Lipschitz. At a differentiability point compress $K$ to a fixed orthonormal basis of the current leading space. The log determinant of identity plus this compression touches $F_w$ from below by interlacing, so their derivatives agree. Integrating proves the first assertion. The weights $\tr P(I+K)^{-1}M_h$ lie in $[0,1]$ by rank-one domination and sum to $D_w$. Through degree $r$ there are $O_p(r^p)$ indices for $r\ge1$. Above it use \eqref{e:ahmoment} divided by $r$. Taking $r=\max(1,F_w(a,s)^{1/(p+1)})$ gives the second assertion. Finally, in \eqref{e:ahtail} the tail beyond $w$ contributes at most $2D_\infty(1,s)$. Hence $G=F_\infty(1,s)$ satisfies $G\le F_w(X)+C_p(1+G^{p/(p+1)})$, giving the claim.
\end{proof}

\smallhead{Local coordinates.}
Choose a fixed radius $\delta$ that is a negative integer power of two with $4\delta<1$ and $4L\delta e^{2LA}<\pi/8$. Use grid centers $d\in[-1,1]^p$ of spacing $\delta$ including the endpoints. Route each input to a nearest center using a reading of sup error at most $\delta/8$, resolving ties deterministically. Then $u=(x-d)/\delta$ has sup norm at most $5/8$. We keep separate algorithms on the finitely many subsequences. For each subsequence of rescaled inputs $U$,
\begin{equation}\label{e:ahchart}
                         F_w(U)\le C F_w(X).
\end{equation}
Indeed, $u^h$ as a polynomial in $x$ has absolute coefficient sum at most $(2/\delta)^{|h|}$. For any vector $y$ on the subsequence, its inner product with each original monomial of degree at most $|h|$ has modulus at most $e^{|h|/2}(y^\T K_1^{\rm sub}y)^{1/2}$, by the monomial expansion of the principal submatrix. Choose $b>1$ with $e^{-b}(2\sqrt e/\delta)^2<1$. Squaring and summing yields $K_b(U)\preceq C K_1^{\rm sub}$. Lemma~\ref{l:ahscale} and interlacing prove \eqref{e:ahchart}.

For the shallow family alone the same construction works with a dyadic $\delta$ of order $(1+L)^{-1}$ satisfying $4L\delta<\pi/8$. Indeed each preactivation is affine in the input, so no iteration of the imaginary-part bound is needed. This removes the depth-dependent factor from the number of charts for that restricted problem.

Every local logit $g(u)=f(d+\delta u)$ for $f\in\mathcal U$ is holomorphic near the closed complex polydisc $|u_j|\le4$ and uniformly bounded there. On $|\operatorname{Im} z|\le\pi/4$, both $|\tanh z|\le1$ and $|\tanh' z|\le2$. At residual step $j$ the imaginary sup norm grows by a factor at most $1+2L\alpha_j$ as long as the preactivations are in that strip. Induction using the chosen $\delta$ puts every preactivation in $|\operatorname{Im}z|\le\pi/8$. The state sup norm is at most $2+A$. For either size-$q$ family, moving all scalar parameters by at most $r$ between admissible points changes the local logit in complex sup norm by at most $C q r$. For shallow networks sum the readout and activation differences. For residual networks the discrepancy at a step is at most $(1+2L\alpha_j)$ times the previous discrepancy plus $C(1+\alpha_j)r$, by the segment derivative bound and the fixed state dimension $p+1$.

\smallhead{Growing dyadic rows.}
Write $\widehat g_h$ for the Taylor coefficients at zero. Work on one subsequence, using its own visit count $t$. Let
\[
 \phi_h(u)=2^{-|h|}u^h,\qquad \theta_h(g)=2^{|h|}\widehat g_h,\qquad
 g(u)=\langle\theta(g),\phi(u)\rangle .
\]
Cauchy's estimate gives $\nm{\theta(g)}_2\le C$ and a displacement bound $Cqr$ in the same norm for the preceding parameter perturbation. Keep degrees through $12l_t$ and round both rescaled inputs and retained features to errors at most $2^{-8l_t}$ with common dyadic precision at each stage. Keep the constant exact. Denote the resulting row, written as a column, by $v_t$ and pad it by zeros in all future dimensions. There are $m_t=O_p(l_t^p)$ coordinates. Omitted squared feature norm is at most $C_p2^{-12l_t}$ by geometric summation with polynomial multiplicities. On the real cube each coordinate has Lipschitz constant at most $|h|2^{-|h|}$ in sup norm. Consequently
\[
             \sum_{t\ge1}\nm{v_t-\phi(u_t)}_2\le C_p .
\]
The comparator logits $a_t=v_t^\T\theta(g)$ are in a fixed interval $[-R,R]$ with integer $R$, and replacing $g(u_t)$ by $a_t$ costs $O(1)$ total loss by Lipschitz continuity.

For a local prefix of length $n$, any subset $I$ of its rows and $0<s\le1$,
\begin{equation}\label{e:ahgram}
 \log\det\Big(I_{m_n}+s\sum_{i\in I}v_i v_i^\T\Big)
                    \le C\big(1+F_\infty(1,s)\big)
\end{equation}
where the right side uses $U$. Enlarge the subset to the entire prefix. If $V$ stacks the rounded rows and $E$ their errors, then $VV^\T\preceq2K_{\log4}(U)+2EE^\T$. Here $K_{\log4}\preceq K_1$ termwise and $\tr EE^\T=O(1)$. A positive increment above identity increases log determinant by at most its trace, by integration of the derivative. This proves \eqref{e:ahgram} even though the coordinate cutoff changes with time.
\section{One quadratic statistic for many centers}\label{s:ahpotential}

Fix a local component, starting on any visit with zero $H,b$. Give the coefficient vector $\theta$ a prior $\mu$ whose finite-dimensional marginals are consistent under projection. The component stores only the matrix $H$ and vector $b$ for the tilt
\[
 D_{H,b}(\theta)=b^\T\theta-\tfrac12\theta^\T H\theta,\qquad
 Z(H,b)=\int e^{D_{H,b}(\theta)}\,\ud\mu(\theta).
\]
At each visit pad $H,b$ by zeros to the current dimension. This leaves $Z$ unchanged. The priors below are mixtures of Gaussians and have finite $Z$ for every $H\succeq0$ used here.

\subsection{Selecting a bounded forecast}

Choose dyadics $0<\gamma\le\min_{|z|\le R}\sigma'(z)$ and $0<\eta\le4\gamma$. For a trial $z\in[-R,R]$ and $u=v_t^\T\theta$ form
\begin{equation}\label{e:ahtrial}
 h_y(z,u)=\eta\left[(\sigma(z)-y)(z-u)-\tfrac{\gamma}{2}(z-u)^2\right],
 \qquad A_y(z)=\E_{H,b}\exp h_y(z,u)
\end{equation}
with expectation under the normalized tilt. The global curvature choice is restrictive. At the endpoint $R$ the local second derivative of logistic loss is $e^{-R}/(1+e^{-R})^2$, so a uniform quadratic minorant on the whole interval must use curvature at most this value. Outside the interval no positive global curvature works, since the loss grows at most linearly. A local improvement would need to preserve the trial inequality and the comparator bound separately. These trials keep the Gaussian variable $u$ unbounded. Hoeffding's lemma for $y$ drawn with mean $\sigma(z)$ gives
\begin{equation}\label{e:ahsafe}
 (1-\sigma(z))A_0(z)+\sigma(z) A_1(z)\le1,
\end{equation}
since the exponent from the linear term is at most $\eta^2(z-u)^2/8$ after taking the log moment generating function. The negative quadratic in \eqref{e:ahtrial} bounds the exponential and its $z$ derivative uniformly in $u$. The same holds for the derivative in the probability when $\sigma(z)$ is replaced by a free number in $[0,1]$.

Let $\eps_t=c\,2^{-6l_t}$ for a sufficiently small fixed dyadic $c>0$. Suppose each $A_y(z)$ is returned to absolute error at most $\eps_t$. We use the defensive forecasting principle of \cite{defensive} and add a boundary decision for the comparator interval.
\begin{enumerate}
\item If the estimate of $A_0(-R)$ exceeds $1+2\eps_t$, set $z=-R$ and skip the update if the outcome is zero. Otherwise, if the estimate of $A_1(R)$ exceeds $1+2\eps_t$, set $z=R$ and skip the update if the outcome is one.
\item In all other cases start with endpoints $a=-R$, $d=R$. At their midpoint, if the estimate of $A_0$ is at most $1+2\eps_t$, replace $a$ by the midpoint. Otherwise replace $d$. Stop when $d-a\le\eps_t$ and use $z=a$. Update for either outcome.
\end{enumerate}
The retained endpoints in step 2 satisfy $A_0(a),A_1(d)\le1+3\eps_t$ by \eqref{e:ahsafe}. Thus every update has $A_y(z)\le1+C\eps_t$, by uniform Lipschitz continuity in step 2 and \eqref{e:ahsafe} in step 1. This bisection needs $O(l_t)$ trials and makes no monotonicity assumption on $A_y$.

Predict a dyadic $p_t$ within $\eps_t$ of $\sigma(z)$. All these probabilities stay in a fixed compact subinterval of $(0,1)$. On an update use
\begin{align}
 H^+&=H+\eta\gamma v_tv_t^\T,\qquad
 b^+=b+\eta\big(\gamma z-(p_t-y_t)\big)v_t,\label{e:ahupdate}\\
 d_t&=\eta\big((p_t-y_t)z-\gamma z^2/2\big).\nonumber
\end{align}
The quantity $d_t$ is used only in the proof. The expectation of the exponential in \eqref{e:ahtrial} with $p_t$ inserted equals $e^{d_t}Z(H^+,b^+)/Z(H,b)$ by expansion. The probability derivative bound keeps this ratio at most $1+C\eps_t$. On a skip leave $H,b$ unchanged and take $d_t=0$. Telescoping yields $\sum_t d_t+\log Z(H,b)\le C$ at every terminal state.

For every $\theta_*$ with $|v_t^\T\theta_*|\le R$ on the component's visits, the loss curvature on $[-R,R]$ gives
\begin{equation}\label{e:ahcomparator}
 \eta\sum_t\big[-\log p_t(y_t)-\ell_{y_t}(v_t^\T\theta_*)\big]
       \le C+D_{H,b}(\theta_*)-\log Z(H,b),
\end{equation}
where $p_t(1)=p_t$ and $p_t(0)=1-p_t$. Indeed before rounding the per-update difference times $\eta$ is at most $h_{y_t}(z,v_t^\T\theta_*)$. Probability and gradient rounding cost $O(\eps_t)$ on the bounded comparator. On a skip the endpoint is optimal for that outcome over the entire allowed interval. The sum of all rounding costs is bounded.

\subsection{Integrating out the residual}

Use a random center $m$ of law $\pi$ and independent Gaussian noise of covariance $\tau^2 I$ in each finite dimension, $0<\tau\le1$. All Gaussian integrations and ball comparisons below are in the current finite projection. The center vectors can be compared in the full coefficient norm, which bounds the norm after projection. Consistency does not require an infinite sequence of independent Gaussian coordinates to be square summable. Completing the square gives
\begin{align}
 Z(H,b)&=\det(I+\tau^2 H)^{-1/2}\int e^{P(m)}\,\ud\pi(m),\label{e:ahpartition}\\
 P(m)&=D_{H,b}(m)+\tfrac{\tau^2}{2}(b-Hm)^\T(I+\tau^2H)^{-1}(b-Hm).\nonumber
\end{align}
Equivalently $P(m)=\max_a[D_{H,b}(a)-\nm{a-m}_2^2/(2\tau^2)]$. If the ball $\nm{m-\theta_*}_2\le C_1\tau$ has mass at least $e^{-J}$, substituting $a=\theta_*$ gives from \eqref{e:ahcomparator}
\begin{equation}\label{e:ahcentral}
 \sum_t\big[-\log p_t(y_t)-\ell_{y_t}(v_t^\T\theta_*)\big]
        \le C\big(1+J+\log\det(I+\tau^2 H)\big).
\end{equation}
Here $C_1$ is fixed. Every center in the prior uses the same statistic \eqref{e:ahupdate}. A trial requires the log normalizers before and after its proposed update, and the corresponding scalar $d_t$. The integrals are recomputed from $H,b$ when needed.
\section{When to start a component}\label{s:ahactivation}

On each subsequence maintain the base component $m=0,\ \tau=1$ on every visit. It gives $J=0$ in \eqref{e:ahcentral} for all $\theta(g)$ by their uniform norm bound. Its regret through any prefix is at most $C(1+G_t)$, where
\[
          G_t=\log\det\Big(I_{m_t}+\sum_{i\le t}v_iv_i^\T\Big),\qquad G_0=0 .
\]
Indeed $\eta\gamma\le1$ and skips only reduce the matrix. This statistic includes the current row. Writing $D_{t-1}=I+\sum_{i<t}v_iv_i^\T$ in the padded dimension, the determinant lemma gives
\[
 G_t-G_{t-1}=\log(1+v_t^\T D_{t-1}^{-1}v_t)
 \le\log(1+\nm{v_t}_2^2)=O_p(1).
\]
The gate can therefore be tested immediately after receiving the input. At the first crossing the preceding prefix is below threshold, and even the crossing visit has bounded overshoot.

\smallhead{Centers.}
For integers $q,k\ge1$ put
\begin{equation}\label{e:ahcode}
       \tau=2^{-k},\qquad J_{qk}=q\big(k+\lceil\log_2(2q)\rceil\big).
\end{equation}
Use one component for each of the two size-$q$ families, with center $m=\theta(g)$ for an admissible local network. We give two priors on its parameters. Both secure \eqref{e:ahcentral} with $J\le C J_{qk}$ against every comparator in that family. Parameter dimension is at most $C_p q$.
\begin{enumerate}
\item For part 1 of Theorem~\ref{t:ahmain} use uniform mass on the feasible grid points of spacing $2^{-k-\lceil\log_2 q\rceil}$ in all coordinates. There are at most $\exp(CJ_{qk})$ points even in the full bounding box. Rounding toward zero preserves every budget and moves the coefficient vector by at most $C\tau$.
\item For part 2 use normalized Lebesgue measure on the convex polytope of feasible parameters. It has full dimension since it contains a box of side $c_0/q$ for a constant $c_0>0$, taking the step sizes positive in the residual family. For any parameter vector $a$, the image of the whole polytope under $b\mapsto (1-\alpha)a+\alpha b$, with $\alpha=c_1\tau/q$ and $c_1$ sufficiently small, stays feasible and within sup distance $\tau/q$ of $a$. The image has relative volume $\alpha^{\dim(a)}\ge e^{-C J_{qk}}$. Apply the same coefficient displacement bound.
\end{enumerate}
The priors select exact coefficient vectors. Their projections to the growing feature spaces are therefore consistent.

\smallhead{Activation and pooling.}
Start a component on the first local visit satisfying
\begin{equation}\label{e:ahgate}
                       G_t\ge J_{qk}\log 2 .
\end{equation}
Use that visit's current feature dimension with $H,b$ initialized to zero. Retain the component thereafter. A cap can exclude $q>W$ or $J_{qk}>B$. Through time $t$ there are at most $C(1+G_t)\log(2+G_t)$ components, by summing the upper bounds on $k$ over $q\le G_t/\log 2$. In particular the procedure requires only a finite list at every visit.

Initially the base has all the prior mass. On each activation split off $2^{-q-k-2}$ units of original mass for that family and copy the base's cumulative log likelihood to the new component. Since the total possible splits across both families are at most $1/2$, the base retains at least half the original mass. Mix the current probabilities in proportion to mass times past likelihood. Splitting leaves the old sum of weighted likelihoods unchanged. Its ratio after observing a bit to its preceding value is the mixture probability of that bit. Thus the log loss of the mixture is at most the loss of any active component, including the copied prefix, plus $(q+k+2)\log 2$. Comparison to the base costs at most $\log 2$. Section~\ref{s:ahbits} accounts for computing this mixture at finite precision.

\smallhead{Choosing a comparison in hindsight.}
Fix a completed local design $U$, write $F=F_w(U)$, and take $\lambda_i$ from $K_1(U)$. If $\lambda_{w+1}\le1$, the base suffices by \eqref{e:ahgram} and \eqref{e:ahtail} at $s=1$. This also gives the full comparison for $\mathcal U$ at $w=\infty$. Otherwise take
\[
                  q=w,\qquad k=\big\lceil\tfrac12\log_2\lambda_{w+1}\big\rceil .
\]
Then $w\le2D_w(1,1)\le C(1+F^{p/(p+1)})$ by Lemma~\ref{l:ahscale}. Therefore $w\log(2w)\le C(1+F)$. Also $w\log(1+\lambda_{w+1})\le F$, so $J_{qk}\le C(1+F)$. On the prefix before activation the copied base costs at most $C(1+J_{qk})$ by \eqref{e:ahgate}, even if the gate never opens. On the active suffix use \eqref{e:ahcentral}. Its determinant is bounded by \eqref{e:ahgram} with $s=\tau^2$, which costs at most $C(1+F)$ by \eqref{e:ahtail} since $\tau^2\lambda_{w+1}\le1$. This also pays the mixing overhead.

Summing over the fixed number of occupied subsequences proves \eqref{e:ahregret} by \eqref{e:ahchart}, absorbing constants by $F_w(X)\ge\log(1+n)$. Every required local index has $J_{qk}\le C_0F_w(X)$, which proves the budget claim. No eigenvalue computation is used in the predictor.
\section{Bit costs and the all-size implementation}\label{s:ahbits}

In this section a polylogarithmic cost means $l_t^{O(1)}$ at local visit $t$, with constants depending only on the fixed architecture bounds and $p$. Summing the storage over the finitely many subsequences preserves this bound in the global clock.

\subsection{Operations common to both algorithms}

\smallhead{Exact statistics.}
The monomials can be evaluated exactly on rounded inputs by integer powers followed by dyadic rounding. Exponents are $O(l_t)$, so intermediate bit lengths are polynomial in $l_t$. The stored features, bisection logits and probabilities are dyadics with $O(l_t)$ bits. Products of a fixed number of these dyadics have common denominator a power of two with exponent $O(l_t)$ across all visits so far. As all statistics in \eqref{e:ahupdate} and the routing Gram matrix have entries of magnitude at most $Ct$, each entry can be accumulated exactly with $O(l_t)$ bits. Enlarging the dimension merely appends zeros.

Compare the determinant defining $G_t$ to integer powers of two using rational arithmetic. The number of threshold tests is polynomial in $1+G_t$ since the determinant's binary order bounds both indices in \eqref{e:ahgate}. Moreover
\[
 G_t\le C(1+F_\infty(U_{1:t})),\qquad
 G_t=O(l_t^{p+1})
\]
by \eqref{e:ahgram} and the dimension and trace of the Gram matrix. Thus all active $q,k$ and the bit lengths of $2^{-k}$ are polylogarithmic. For this and subsequent determinant and inverse computations, clear a common denominator and use exact elimination. The bit lengths of minors are polynomial in the input bit lengths and dimension by Hadamard's bound. Fraction-free elimination therefore takes polylogarithmic bit work. Both Gram matrices with identity added and $I+\tau^2H$ are positive definite.

\smallhead{Trial accuracy.}
First replace the probability in a trial by a dyadic with error a sufficiently small fixed multiple of $\eps_t$. Use it throughout that trial including its scalar term. The derivative bound following \eqref{e:ahsafe} keeps the resulting absolute error in $A_y$ below $\eps_t/4$. The quadratic coefficients in \eqref{e:ahpartition} are now rational. Its matrix inverse has norm at most one. As $\nm H_{\op},\nm b_2\le Ct$ for either trial state, both $|P|$ and $\nm{\nabla P}_2$ are at most $C(2+t)^2$ on the ball of possible centers enlarged by one. It suffices to approximate every center to Euclidean error $c_2\,2^{-12l_t}$ for a sufficiently small constant $c_2$. Indeed a uniform perturbation of a log integrand by at most $r$ changes its log integral by at most $r$, by multiplying the integral by factors between $e^{-r}$ and $e^r$.

Compute both log normalizers in a trial to a small fixed multiple of $\eps_t$. The resulting error in $A_y$ is within the remaining tolerance since the true factor is uniformly bounded. After subtracting log normalizers and adding the scalar term, a value below $-C l_t$ can be treated as giving zero factor for sufficiently large $C$. This avoids evaluating exponentials of very large magnitude. To take the log of a positive rational, scale by a power of two to $[1,2)$ and use the series for $2\operatorname{arctanh}((x-1)/(x+1))$, including for $\log 2$. Its geometric tail needs only linearly many terms in the desired bit precision, allowing guard bits for the scaling exponent. For exponentials of polylogarithmic magnitude, Taylor expansion uses polynomially many terms in magnitude and precision by the factorial tail. Exact rational series arithmetic followed by rounding suffices in both cases.

\smallhead{Mixture accuracy.}
Store for each active component and the base a dyadic log likelihood, updated by adding the log of its actual probability of the bit to error at most $\eps_t$. The common denominator exponent can again be taken $O(l_t)$ and the magnitude is $O(t)$. Copy this stored value on activation. Original masses are exact dyadics of polylogarithmic length, with the remaining base mass obtained by subtraction. Use a common maximum shift of the log weights for normalization. After shifting, at least one exponential equals one and the number of terms is polylogarithmic. Calculate the log weights and exponentials accurately enough for absolute probability error $O(\eps_t)$, discarding terms with log gap above $C l_t$. A sufficiently large constant times $l_t$ fractional bits suffices by summing the errors. Round the resulting probability to a dyadic within the same tolerance.

For the accumulated loss, let $S_t$ be the sum of the original masses times exponentials of the stored log likelihoods after observing the bit. Splitting preserves $S_{t-1}$. The ratio $S_t/S_{t-1}$ differs from the exact weighted prediction using those stored histories by a factor between $e^{-\eps_t}$ and $e^{\eps_t}$. Rounding the prediction costs $O(\eps_t)$ in log units because all probabilities are bounded away from zero and one. The ratios telescope. The final stored log likelihood for any one component also has error at most $\sum_t\eps_t$ on its full path. Thus both effects combined cost only $O(1)$ in the comparison of Section~\ref{s:ahactivation}.

\subsection{Computing a center on demand}

For the grid prior enumerate tuples by a counter and reject infeasible ones. Only $O(J_{qk})$ counter bits are needed. To obtain the Taylor vector of a given tuple take $M=C_3l_t$ with $C_3$ a large integer. Evaluate the network on the product of $M$th roots of unity multiplied by two in each local input coordinate. The discrete Fourier average at $h$, $|h|\le12l_t$, equals
\begin{equation}\label{e:ahalias}
       \sum_{j\in\mathbb N_0^p}2^{|h+Mj|}\widehat g_{h+Mj}.
\end{equation}
Indeed every $h_i<M$ and the Taylor series converges absolutely there. The first term is the desired coefficient and the remaining terms sum in modulus to at most $C 2^{-M}$ by the Cauchy bound. Choose $C_3$ to put the aggregate Euclidean error below half the center tolerance.

All $M^p$ evaluations have polylogarithmic cost. Angles and roots of unity can be computed by convergent series, for example Machin's formula for $\pi$ and the sine and cosine series. The tanh formula $1-2/(1+e^{2z})$ uses a denominator uniformly separated from zero on the fixed argument box in $|\operatorname{Im}z|\le\pi/4$. The exact preactivations lie in the smaller strip of half that width. At a residual step an existing state error grows by a factor at most $1+2L\alpha_j$ plus the local arithmetic error, as long as that margin is respected. The product of the factors is at most $e^{2LA}$. Inductively, arithmetic error at most $\rho$ per step gives total error $Cq\rho$ when $\rho$ is small enough to preserve the margin. Shallow summation has at most the same loss. Since all dimensions, $q$ and the Fourier evaluation count are polylogarithmic, using sufficiently many guard bits within polylogarithmic precision meets the other half of the tolerance. Take real parts of the resulting coefficients.

For each log integral run through the entire box twice, first finding the maximum computed $P$ over feasible points and then summing exponentials after subtracting that maximum. The sum is at least one. Keep $O(J_{qk}+l_t)$ fractional bits and discard terms whose log gap exceeds a large constant times $J_{qk}+l_t$. The box cardinality bound controls the total absolute error from these operations. The earlier error in the individual log terms is charged once by the multiplicative integral bound. The uniform grid normalization cancels in the trial ratio. No computed center enters the stored update.

This proves polylogarithmic working space. The bit work is polylogarithmic times $\exp(C J_{qk})$ for each activated index. By \eqref{e:ahgate}, \eqref{e:ahgram} and \eqref{e:ahchart}, $J_{qk}$ is at most $C'F_\infty$ on the global prefix, and at most $B$ when budgeted. Finally $F_\infty(X_{1:t})=O(l_t^{p+1})$ directly on the original design. Truncating the expansion of $K_1$ after degree $4l_t$ leaves a tail of trace $O_p(1)$, while the bounded-degree part has rank $O_p(l_t^p)$ and trace $O_p(t)$. This proves part 1 of Theorem~\ref{t:ahmain}.
\section{Continuous centers at fixed size}\label{s:ahfixed}

We prove part 2 of Theorem~\ref{t:ahmain}. For each $q\le W$ let $\Theta_q$ be the feasible parameter polytope and $\beta\in\Theta_q$ the parameter vector. Its dimension is fixed for this computation. The remaining task is to evaluate the logarithm of
\begin{equation}\label{e:ahcontinuous}
                 \int_{\Theta_q}\exp\{P(m(\beta))\}\,\ud\beta
\end{equation}
to within a small constant times $\eps_t$. Here $m(\beta)$ is the local Taylor vector through degree $12l_t$. The normalizing volume is common to the two integrals of a trial and cancels. We construct a polynomial approximation to this vector before applying an integration algorithm.

\smallhead{A uniform approximation on the complex input box.}
Choose an integer $K\ge2$ large enough that all exact preactivations have real part bounded by $K/2$, for instance $K>2L(2+A)+2$. We approximate on $|\operatorname{Re}z|\le K/2$, $|\operatorname{Im}z|\le\pi/6$, leaving slack around the exact strip. For $z/K$ use the ellipses with foci $\pm1$ and semiminor axes $b_1=2/(3K)$ and $b_2=3/(4K)$. The rectangle lies inside the first since
\[
 \frac{1}{4(1+b_1^2)}+\left(\frac{\pi/6}{K b_1}\right)^2
\]
is below one, and the outer ellipse stays in the bounded strip $|\operatorname{Im}z|<\pi/4$.

Write $r_i=b_i+\sqrt{1+b_i^2}$. The Laurent expansion of $\tanh(K(\zeta+\zeta^{-1})/2)$ on the annulus bounded by radii $r_2^{-1},r_2$ gives Chebyshev coefficients of modulus at most $2r_2^{-j}$ by Cauchy's formula and symmetry. On the inner ellipse $|T_j(z/K)|\le r_1^j$. The tail after degree $D$ is thus at most $2(r_1/r_2)^{D+1}/(1-r_1/r_2)$. Since $\log(r_2/r_1)=\Theta(1/K)$, degree $O(K(l_t+\log(2K)))$ suffices for any prescribed inverse power of $2+t$.

For a rational implementation take the discrete cosine coefficients on $2D+2$ equally spaced angles around the circle, retaining degrees through $D$. The discrete Fourier average aliases only indices congruent modulo $2D+2$. For $0\le j\le D$ the additional coefficient error is at most $4r_2^{-(2D+2-j)}/(1-r_2^{-(2D+2)})$, so the same degree order suffices on the inner ellipse. Compute the real samples and cosines by Taylor series with rational rounding, using $O_K(l_t)$ bits of accuracy with a sufficiently large constant. The accumulated error is bounded by the coefficient error times $\sum_{j\le D}r_1^j$. Converting the rounded coefficients by the Chebyshev recurrence gives rational coefficients of polynomial bit length.

Compose this polynomial through the network in the formal local inputs and real parameters. If the activation error is $\rho$, a residual step propagates the previous state error by at most $1+2L\alpha_j$ and adds at most $\alpha_j\rho$. The total error is at most $A e^{2LA}\rho$. The slack in the rectangle justifies the induction for sufficiently small $\rho$. The shallow sum has error at most $A\rho$. All these estimates hold throughout the complex polydisc of radius four, uniformly over $\beta\in\Theta_q$. Cauchy's estimate applied to the difference bounds the Euclidean error of the vector of Taylor coefficients multiplied by $2^{|h|}$ by $C\rho$, since $\sum_h4^{-|h|}<\infty$. Choose $\rho$ to meet the center tolerance of Section~\ref{s:ahbits}. Extracting the local input coefficients now gives polynomials in $\beta$.

\smallhead{Description length and integration.}
For fixed $W$, all the resulting degrees are polynomial in $l_t$. At each step the previous degree plus one is multiplied by at most $O_K(l_t)$. For shallow sums the degree is only $D+1$ regardless of width, since the units are added. A common denominator can be raised to the activation degree and multiplied by a common denominator for the scalar polynomial and fixed constants. The logarithm of the sum of absolute cleared coefficients satisfies the same type of bound by submultiplicativity. After the fixed number of compositions the degrees and coefficient bit lengths are therefore polynomial in $l_t$, with powers allowed to depend on $W$. As the number of variables is fixed, direct dense arithmetic has polynomial bit cost in $l_t$. Substituting these approximants into \eqref{e:ahpartition} gives a rational polynomial energy of the same description size. Its uniform error in log units suffices by Section~\ref{s:ahbits}.

Make an affine change from the parameter bounding box to a unit cube, retaining the transformed polytope as the support. Absolute-sum bounds are finite rational linear inequalities by enumerating signs at fixed $W$. The support has positive volume. A rational bound on the absolute energy with polynomial bit length follows from its coefficient sum on the cube. The Gibbs integral theorem \cite[Theorem~2]{ag} computes the log integral of a bounded semialgebraic energy on such a support in deterministic bit time polynomial in the description length, bit length of the energy bound, and requested precision at fixed dimension. Apply it with $O(l_t)$ precision bits. The fixed Jacobian cancels between trial integrals. This proves the required bit cost for \eqref{e:ahcontinuous}. There are polynomially many trials in $l_t$ and the remaining operations were bounded in Section~\ref{s:ahbits}. The cap affects computational cost. The mass, displacement and regret inequalities used the same constants for all sizes.

\section{The role of the horizon}\label{s:ahpadding}

Consider the budgeted version of part 1. It can achieve logarithmic regret in polynomial time for some growing sizes even when both $w\log n$ and $F_\infty$ are much larger. For example, in one dimension take $m=\lceil\exp((\log n)^{2/3})\rceil$ informative rows with $F_\infty$ at least $c(\log m)^2$, available by the worst-design bound in \cite{af}. Fill the other $n-m$ positions with zeros. The constant monomial has rank one and every other monomial vanishes on the added rows. Hence $\lambda_1\le C n$ and $\lambda_2\le C m$ by the trace bound on the remaining terms. With $w=\lfloor(\log n)^{1/3}\rfloor$ we get $F_w=O(\log n)$, while $w\log n$ and $F_\infty$ are both at least of order $(\log n)^{4/3}$ by interlacing.

A horizon-independent algorithm solving even this logarithmic-price regime on every design would also solve the full truncated problem.

\begin{proposition}\label{p:ahpadding}
Fix $D>1$. Suppose a single deterministic causal algorithm independent of the horizon satisfies the first bound of \eqref{e:ahregret} whenever $F_w(X)\le D\log(1+n)$. The same algorithm satisfies that bound on every design, with a constant allowed to depend on $D$.
\end{proposition}
\begin{proof}
Fix the initial play of length $n$, size $w$ and comparator $f$. Write $F=F_w(X)$. Extend the design to length $N>n$ by adding zeros. In the enlarged Gram matrix all new rows are identical. Compress their span in the sample coordinates to the normalized all-ones direction, discarding only zero eigenvalues. Deleting this last coordinate gives the original matrix. By interlacing and the trace bound,
\[
           F_w(X_{1:N})\le F+\log(1+C_pN).
\]
Take $N=\lceil e^{aF}\rceil$ for a sufficiently large constant $a$ depending only on $D,p$. Since $F\ge\log(1+n)$, the right side is at most $D\log(1+N)$ and is $O_{D,p}(F)$. On each added row choose a bit whose probability under $f$ is at least its forecast probability. Such a bit always exists. The extension only increases regret against $f$, and the original forecasts have not changed. The asserted bound follows by applying the hypothesis at length $N$.
\end{proof}

The extension is a proof device. The predictor is unchanged, so a per-row resource bound valid on every play is preserved. A runtime promise restricted to completed low-price instances would require a separate argument. A budget selected from a known horizon can change the initial forecasts, which is why the proposition does not give a polynomial running time bound for part 1.

\subsection{Other analytic families}
For a shallow sum with a fixed entire activation, the complex input polydisc of radius four can be used directly on the original cube. The preactivations lie in a fixed compact disc, so the activation and its derivative are bounded there. This gives the same analytic and parameter displacement estimates without a grid. For a fixed computable activation with polynomial-bit uniform polynomial approximation on that disc, the same upper-bound construction applies to that shallow family. This argument does not supply a matching lower bound. For $\tanh(\beta z)$ the nearest pole is at distance $\pi/(2\beta)$ from zero, so a uniform strip around the real axis cannot be retained as $\beta$ grows. A ReLU unit with a kink in the cube has no such analytic extension.

\subsection{Numerical checks and scope}

We checked the trial and pooling identities in a three-coordinate example using binary64 arithmetic. The rows were $(1,x/2,x^2/4)$ for 400 visits. The first 240 inputs had $x=0$, with label one on the first 65 and zero on the rest. Subsequently $x$ was sampled uniformly on $[-1,1]$ using NumPy's default generator with seed 1337. The label was one exactly when the pooled probability was below $1/2$. We used $R=2$, $\gamma=1/16$, $\eta=1/4$, forty bisection steps, the base and three additional finite center mixtures. We hand-selected the following thresholds, weights and scales to exercise the identities on a short sequence. These test settings need not correspond to the index schedule in Section~\ref{s:ahactivation}. Their thresholds in units of $\log 2$ were $2,3,6$, their prior masses $1/16,1/32,1/128$ and their residual standard deviations $1/2,1/4,1/4$. Each used equal weight on
\[
          (0.5,0.25,0.75),\qquad (0,-0.5,0.6),\qquad (-1,-0.4,1).
\]
All three thresholds were crossed. The base updated 339 times. It skipped 13 updates at $R$ with label one and 48 at $-R$ with label zero. At the selected logits the largest absolute discrepancy between a trial factor from \eqref{e:ahpartition} and 48-node Gauss--Hermite quadrature of the scalar Gaussian mixture was $7.33\cdot10^{-15}$. The absolute gap between accumulated mixture log likelihood and the final log sum of weighted likelihoods was $3.13\cdot10^{-13}$.

These floating-point checks use specified centers and have no certified rounding bounds. They exercise the two endpoint cases and the splitting identity. The general integration cost is a theoretical guarantee with potentially large powers at fixed size. Whether one can obtain \eqref{e:ahregret} for all sizes in polynomial time on every design remains open.

\end{document}